\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\F}{\mathcal{F}}
\newcommand{\ar}[1]{\xrightarrow{#1}}
\title{The Cost of Preserving Utilities in EFX Allocations with Charity}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Given a partial allocation that is envy-free up to any good (EFX), how many
goods must remain unassigned to maintain EFX and each agent's utility?
We allow all goods to change hands. For $n$ agents with nonnegative
additive valuations and $m\le4\fl{2n/3}+2$ goods, the worst-case minimum number
of unassigned goods is
\[
 \max\{0,\min\{n-2,\fl{(m-n-1)/2},\fl{(m-3)/4}\}\}.
\]
For all $m$ this expression is an upper bound within $2+6\sqrt n$ of optimal.
The proof uses a matching between pool goods and sources in the envy graph.
Our lower bounds approach
$n$ even on instances admitting complete EFX without utility floors.
\end{abstract}


\section{Introduction}
Chaudhury, Garg, and Mehlhorn~\cite[Theorem~21]{CGM} exhibited a three-agent
EFX allocation of six of seven goods for which every complete EFX allocation
lowers some agent's utility. We quantify this obstruction.

Let $n\ge1$ agents have additive valuations $v_i$ with nonnegative real weights
on a set $M$ of $m\ge0$ indivisible goods. Write $v_i(x)$ for a singleton value. A partial allocation $X$
consists of disjoint, possibly empty bundles $X_i$. Its \emph{charity} is the size
of the pool $P(X)=M\setminus\bigcup_i X_i$. It is complete if the pool is empty.
Exact envy-freeness up to any good (EFX) requires
\[
 v_i(X_i)\ge v_i(X_j\setminus\{x\})\quad
 \text{for all }i,j\text{ and }x\in X_j,
\]
including goods of zero value. Given a partial EFX allocation $Z$, an
\emph{extension} is any partial EFX allocation $Y$ with $v_i(Y_i)\ge v_i(Z_i)$
for every $i$. We call $v_i(Z_i)$ the utility floor. Goods may be reassigned
or released. Over all valuation profiles $v$ and starts $Z$, define
\[
 C(n,m)=\max_{v,Z}\ \min_{Y\text{ extending }Z}|P(Y)|.
\]
Both extrema exist since $Z$ qualifies and charity lies in $\{0,\ldots,m\}$.
Fixing $Z$ empty gives the unrestricted problem, for which Amanatidis et
al.~\cite[Open Problem~4]{survey} ask whether $o(n)$ charity suffices uniformly in $m$.

\begin{theorem}\label{main}
Put $f=\fl{2n/3}$ and define
\begin{align*}
 U&=\max\{0,\min\{n-2,\fl{(m-n-1)/2},\fl{(m-3)/4}\}\},\\
 S&=\min\{n,\max\{0,\fl{(m-n)/2}\},\fl{m/4}\},\qquad D=\max\{0,2S-n\}.
\end{align*}
Then $C(n,m)=U$ for $m\le4f+2$. For all $n,m$,
\[
 \max\{0,\min\{U,f-1\},S-2-6\sqrt D\}\le C(n,m)\le U\le S.
\]
All positive lower bounds have witnesses admitting complete EFX without floors.
\end{theorem}

\begin{corollary}
If $n\to\infty$ and $m/n\to c<\infty$, then
$C(n,m)/n\to\min\{1,\max\{0,(c-1)/2\},c/4\}$.
\end{corollary}
\begin{proof}
Divide by $n$ and use $D\le n$.
\end{proof}

For the unrestricted problem, Chaudhury et al.~\cite[Theorem~8]{CKMS} obtained
charity at most $n-1$ for normalized monotone valuations. Berger et
al.~\cite[Theorem~4.1]{BCFF} obtained $n-2$ for additive valuations with $n\ge2$,
and Ghosal et al.~\cite[Theorem~1]{GPNV} obtained $d-2$ for $d\ge2$ distinct
additive valuations. Theorem and lemma numbers refer to the cited preprints.
Our cyclic examples extend the exact range beyond $m\le2n$.

\section{Improving cycles}
\begin{proposition}\label{upper}
Every partial EFX allocation has an extension whose charity $k$, if positive, satisfies
\begin{equation}\label{three}
 k\le n-2,\qquad 2k\le m-n-1,\qquad 4k\le m-3.
\end{equation}
\end{proposition}

Choose an extension $X$ maximizing $\sum_i v_i(X_i)$, breaking ties by maximizing
the number of assigned goods. Put $u_i=v_i(X_i)$ and $P=P(X)$. Assume $k=|P|>0$.
Agent $i$ envies $T$ if $v_i(T)>u_i$.
Call $T$ safe if nobody envies any proper subset. All $X_i$ are safe by EFX
and monotonicity. Disjoint safe bundles preserving all $u_i$ give an extension,
contradicting optimality if anyone gains strictly or more goods are assigned.

Every pool good is worth at most $u_i$ to each $i$, since otherwise $i$ could
take it alone and release $X_i$. Safety gives the same bound for goods in
nonsingleton bundles. Any pair drawn from these goods and $P$ is thus safe.

\subsection{Source trees}
We use minimally envied sets~\cite[Section~2]{CKMS} and champion
cycles~\cite[Lemma~3.5 and Corollary~3.6]{BCFF}.
Draw $i\to j$ if $i$ envies $X_j$. A directed cycle would improve its agents
by giving each the successor's bundle. Keeping one incoming arc per nonsource
therefore gives a forest directed away from $s$ roots, the sources.

For each root $r$ and $g\in P$, $X_r\cup\{g\}$ is unsafe, else $r$
could take it. Choose a smallest envied subset $T(r,g)$ and a witness who
envies it. This subset is proper by unsafety and safe by minimality.
Since neither $X_r$ nor $\{g\}$ is envied,
\[
 T(r,g)=Q(r,g)\cup\{g\},\qquad \varnothing\ne Q(r,g)\subsetneq X_r.
\]
Thus roots hold at least two goods. No bundle is empty since it would be unenvied.
With $f_g(r)$ the root of the witness's tree, record the arc $f_g(r)\ar g r$.
Call it a pair arc if $|T(r,g)|=2$ and a larger arc otherwise.

\begin{lemma}\label{cycle}
No directed cycle of roots, including a loop, has distinct labels.
Consequently $s\ge k+1$ and $2k\le m-n-1$.
\end{lemma}
\begin{proof}
For each arc $p\ar g r$ on a simple cycle follow the tree path from $p$ to
the witness. Give each vertex before the witness its successor's old bundle,
and the witness $T(r,g)$. These paths lie in different trees. Each cycle root
releases its bundle for its incoming arc, and each nonroot on a path passes
its bundle to its predecessor. Others keep their bundles. Distinct labels
therefore give disjoint safe bundles strictly improving all path agents.
This argument works with any choice of witness.

If $k\ge s$, prepend incoming arcs of unused labels from any start as
in~\cite[Lemma~12]{Mahara}. Within $s$ steps a root repeats, giving a
forbidden cycle. Hence $m-k\ge n+s\ge n+k+1$.
\end{proof}

\subsection{Replacing a repeated label}
Consider a pair arc $r\ar g t$ on a cycle where the tree of $r$ has one
vertex. Then $r$ envies $\{x,g\}=T(t,g)$. In two cases we can replace $g$
by a good $d\in X_r$ omitted by the incoming arc.
\begin{enumerate}
\item If $|X_r|=2$, the incoming arc takes just one good of $X_r$. Let $d$
be the other. The pair $(X_r\setminus\{d\})\cup\{g\}$ is safe.
\item If $|X_r|=3$ and the incoming arc is larger with label $g$, its safe
set is $(X_r\setminus\{d\})\cup\{g\}$ for the unique omitted $d$.
\end{enumerate}
In either case giving this safe set to $r$ in place of $X_r$ cannot
improve $r$, so $v_r(d)\ge v_r(g)$. Thus $\{x,d\}$ is safe and improves $r$.
Replacements use distinct tails' omitted goods and leave the goods taken from
heads unchanged. A cycle is therefore impossible whenever the pool labels
still needed after simultaneous replacements are distinct.

\section{Counting pool labels}
Among roots with one-vertex trees call those holding two goods \emph{ordinary}
and let $\F$ consist of those holding three. On a path charge larger arcs to heads
and pair arcs to tails, subject to replacement.
\begin{center}
\begin{tabular}{lc}
\hline
Root & Capacity\\
\hline
Ordinary & 0\\
Two goods, nontrivial tree & 1\\
Member of $\F$ & 1\\
All others & 2\\
\hline
\end{tabular}
\end{center}
For a tree of $a$ agents whose root holds $b$ goods, capacity is at most
$(a-1)+(b-2)$. Each nonroot holds at least one good, so total capacity
satisfies $B\le m-k-2s$.

\begin{lemma}\label{match}
We have $k\le B$, strictly if some nonordinary root lies outside $\F$.
\end{lemma}
\begin{proof}
Suppose $k>B$, or $k=B$ with such a root. Start a path at that root in
the equality case and anywhere otherwise. Prepend arcs up to the first
repetition. A root in $\F$ has only one unit for two possible charges.

Let $R$ be the roots of $\F$ off the path and $V$ the unreserved labels.
Join $r\in R$ to $g\in V$ if $f_g(r)\ar g r$ is a pair arc. Choose a maximum
matching and an unmatched label $g$, sometimes prescribed by the preceding
step. We verify $|V|>|R|$ below.

At the current first root $t$ prepend $p\ar g t$ with $p=f_g(t)$. Stop if $p$
repeats, using $g$ for closure. Otherwise reserve $g$ at $t$ for a larger arc.
For a pair arc reserve nothing if $p$ is ordinary, by replacement 1, and
reserve $g$ at $p$ otherwise. Only a pair arc from $p\in\F$ needs further action.
\begin{itemize}
\item If $p$ was adjacent to $g$, maximality forces $p$ to be matched to
some $h$. Delete $p,g$ and remove the edge $ph$. The remaining matching
is maximum in the updated graph, since a larger one together with $pg$
would improve the old matching. Use this matching and the now unmatched
$h$ next. The incoming arc at $p$ will be a pair, costing $p$ nothing.
\item Otherwise immediately prepend $f_g(p)\ar g p$, a larger arc.
Share the reservation at $p$ by replacement 2. Stop on repetition.
Otherwise the new first root has used no capacity on its larger outgoing arc.
\end{itemize}
Resume free choices unless prescribed otherwise.

Before repetition each vertex occurs at most once as head and once as tail. Two-good
roots receive only pair arcs. Each member of $\F$ sending a pair receives
a pair or shares a label if an incoming arc is added. Thus charges fit the
table, and all $|R|$ units off the path in $\F$ are unused. In the equality
case the starting root remains last and has an additional unused unit for
an outgoing pair. At most $B-|R|$ labels are reserved, at most $B-|R|-1$
in the equality case. Hence $|V|>|R|$ whenever a fresh label is needed.

Eventually a vertex repeats. Keep the closing arc and the path from its
head to the earlier occurrence of its tail. No capacity bound is needed
after closure. Replace every ordinary outgoing pair's label by rule 1.
If both arcs sharing a reservation survive, use rule 2 on the pair.
If only one survives it can use the label alone. The remaining labels
are distinct, a contradiction.
\end{proof}

\subsection{Equality}
We adapt the parallel cycle and discarded goods arguments
of~\cite[Lemma~4.2 and Theorems~3.16 and~4.1]{BCFF}.

\begin{lemma}\label{parallel}
If $s=k+1$, all $f_g$ are the same cyclic permutation.
\end{lemma}
\begin{proof}
Applying the maps in any label order from any start visits all $k+1$
roots without repetition by Lemma~\ref{cycle}. If two starts had the same
image under $f_g$, continuing from it in a fixed order would give $k$
distinct roots avoiding both starts. Thus each map is bijective.
Put any two labels $g,h$ last and interchange them. By bijectivity the
common prefix can end at any $r$. The two remaining roots satisfy
\[
 \{f_g(r),f_h(f_g(r))\}=\{f_h(r),f_g(f_h(r))\}.
\]
Unequal first entries force $f_h(f_g(r))=f_h(r)$, contradicting injectivity
and absence of loops. The common map is cyclic by the visit property,
also for $k=1$.
\end{proof}

\begin{lemma}\label{exclude}
The case $s=n=k+1$ is impossible.
\end{lemma}
\begin{proof}
Otherwise all trees have one vertex. Number agents $0,\ldots,k$ in forward
arc order, cyclically. Fix $g$ and write $T_j=T(j,g)=Q_j\cup\{g\}$.
Only $j-1$ can envy $T_j$. Any other witness closes a cycle with the path
from $j$ to that witness of length at most $k-1$, using distinct labels
other than $g$ along the path by Lemma~\ref{parallel}.

Put $W=X_0\setminus Q_0$. Since $0$ cannot improve by taking $T_0$,
$v_0(W)\ge v_0(g)$. Thus $0$ envies $W\cup Q_1$. Take the largest
$j\in\{1,\ldots,k\}$ with $W\cup Q_j$ envied and a smallest envied subset
$E$ thereof, with witness $a$. If $a\ge j$, then
$v_a(T_{a+1})>u_a\ge v_a(T_j)$, so $v_a(Q_{a+1})>v_a(Q_j)$.
Hence $a$ envies $W\cup Q_{a+1}$, contradicting maximality or, for $a=k$,
nonenvy of $X_0$.

Thus $a<j$. Follow the forward path from $j$ through $0$ to $a$ of length
at most $k$. Use $g$ entering $0$ and distinct other labels elsewhere.
Give each tail its selected set and give $a$ the safe set $E$.
The path releases $X_j$ and takes only $Q_0$ from $X_0$, leaving
$E\subseteq W\cup Q_j$ available. All path agents gain strictly, a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{upper}]
Lemma~\ref{cycle} gives the second inequality and $k+1\le s\le n$.
Lemma~\ref{exclude} rules out $k=n-1$. By Lemma~\ref{match},
$m\ge k+2s+B\ge4k+2$. Equality forces $s=k+1$ and $B=k$, so every root
is ordinary or in $\F$. All trees then have one vertex, again contradicting
Lemma~\ref{exclude}.
\end{proof}

\section{Isolated one-agent positions}
Call a bundle unenvied if nobody prefers it to their own.

\begin{lemma}\label{pad}
Suppose $Z_o$ is unenvied initially and $Y_j$ is unenvied in a complete EFX
allocation $Y$. We may add $e$ agents and $e+h$ goods for any integers
$e,h\ge0$, retaining complete EFX and any extension charity lower bound.
\end{lemma}
\begin{proof}
Give each new agent a personal singleton in both allocations, valued at one
and the only good this agent values. Among old agents only $o$ values each
personal good, above $v_o(M)$. Singletons satisfy EFX after deletion.
In any extension the new agents need their personal goods, so $o$ has
utility at most $v_o(M)$. Deleting any companion of a personal good would
violate EFX for $o$. Restriction therefore gives an old extension.

Add $h$ goods worth zero to all to $Z_o$ and $Y_j$, respectively.
Deleting one exposes the old bundle, still unenvied. Removing these goods
from any extension preserves utilities and EFX and cannot increase charity.
\end{proof}

\begin{lemma}\label{sparse}
For $s\ge2$ and $0\le r\le\fl{s/2}$ there is an instance as in
Lemma~\ref{pad} on $2s-r$ agents and $4s-1$ goods with minimum extension
charity $s-1$.
\end{lemma}
\begin{proof}
Index positions modulo $s$. Make position $2j$ single for $0\le j<r$ and the rest
double, so singles are nonadjacent. At a single position $r_i$ holds anchor
$A_i$ and private goods $B_i^1,B_i^2$. At a double position $s_i$ holds
$A_i,B_i$ and $t_i$ holds $C_i$. Write $a_i$ for $r_i$ or $t_i$ respectively.
In addition to these $3s$ goods leave $s-1$ pool goods. Put
\[
 b=1/(100s),\qquad a=1-3b/2,\qquad p=8b/5.
\]
Nonzero weights follow, with $g$ any pool good. Omit $B_{i-1}^1,B_{i-1}^2$
when $i-1$ is double.
\[
\begin{array}{c|l}
 r_i&A_i:1-2b,\quad A_{i+1}:a,\quad B_i^1,B_i^2:b,\quad g:p\\
 t_i&C_i:1,\quad A_{i+1}:a,\quad g:p\\
 s_i&A_i:0.9,\quad B_i:0.1,\quad C_i:1.1,\quad B_{i-1}^1,B_{i-1}^2:0.4
\end{array}
\]
Everyone starts at one. Outsiders see in each nonsingleton at most an
anchor or private goods worth $0.8$. Thus all nonsingletons are unenvied,
including the bundle holding $A_0$, and the start is EFX.

\paragraph{Anchor assignment.}
Each agent needs a large good of positive value ($A$ or $C$), since all
other goods together give at most $2b+sp<1$ to $a_i$ and $0.9$ to $s_i$.
There are exactly $2s-r$ large goods, forcing a bijection. Either $t_i$
takes $C_i$ and $s_i$ takes $A_i$, or $s_i$ takes $C_i$ and $t_i$ needs
$A_{i+1}$ and a pool good. Thus each position takes its own anchor or
\emph{shifts} to its successor's. One shift forces all.

In a full shift, a single position without a pool good needs both private
goods since $a+b<1$. Its double successor's $s_{i+1}$ holds $C_{i+1}$ and
can add only $B_{i+1}$ in positive value, reaching at most $1.2$. Deleting
one private good at $r_i$ leaves value at least $0.9+0.4=1.3$ to $s_{i+1}$.
Thus every position needs a pool good, impossible.

\paragraph{Propagation.}
All positions are unshifted. If $r_i$ gets a pool good, then $1-2b+p<1$
forces a third good. Deleting it leaves value at least $a+p>1$ to $a_{i-1}$,
who needs a pool good to exceed one. The same comparison follows by deleting
$B_i$ if $s_i$ has both $B_i$ and a pool good.

If $t_i$ gets a pool good, deleting it leaves $C_i$, forcing $s_i$ to
reach $1.1$. This requires a private good of a single predecessor, as does
reaching one if $s_i$ lacks $B_i$. Such a predecessor needs a pool good
since $1-2b+b<1$. Hence any pool recipient forces one at the preceding
position. This would require $s$ pool goods, so all $s-1$ stay unassigned.

\paragraph{Complete EFX without floors.}
Choose a double position $j$, possible since $r\le\fl{s/2}$.
Give each $s_i$ its $C_i$ and each $a_i$ the anchor $A_{i+1}$.
Give one pool good to each of $s-1$ distinct anchor holders including $t_j$.
Give \emph{all} $B$ goods to $s_j$.

The bundle at $s_j$ is unenvied. Agent $t_j$ values it at one and has
$a+p>1$. Other $t$ agents see zero, $r$ agents see at most $2b$, and
other $s$ agents see at most $0.1+2(0.4)=0.9$, also when $r=0$.
Deleting either good from an anchor and pool pair leaves at most $a$
for each $a_i$ and $0.9$ for each $s_i$, whose utilities are at least
$a$ and $1.1$, respectively. All remaining bundles are singletons.
\end{proof}

\subsection{The exact range}
Let $K=\max\{0,\min\{U,f-1\}\}$. For $K>0$ take $s=K+1$ and
$r=\max\{0,2s-n\}$. Since $s\le f$, we have $3s\le2n$ and $2r\le s$.
After padding to $n$ agents Lemma~\ref{sparse} requires
\[
 4s-1+n-(2s-r)=\max\{4K+3,n+2K+1\}\le m
\]
goods by definition of $U$. Fill the rest with zeros. Thus $C(n,m)\ge K$,
also true for $K=0$. If $m\le4f+2$, then $\fl{(m-3)/4}\le f-1$, so $K=U$.
Proposition~\ref{upper} gives equality.

This includes $m\le2n$, where
\[
 C(n,m)=\max\{0,\min\{\fl{(m-n-1)/2},\fl{n/2}-1\}\}.
\]
Indeed, adding the last two bounds in \eqref{three} gives $6k\le3n-4$,
hence $k\le\fl{n/2}-1$. Conversely, if $1\le k\le\fl{n/2}-1$ and
$2k\le m-n-1$, then $n\ge2k+2$, so $m\ge4k+3$ and $k\le n-2$.

\section{Consecutive one-agent positions}

\begin{lemma}\label{large}
For integers $q\ge4$, $t\ge0$, let $L=q^2$ and $s=L+t$. There is an instance
as in Lemma~\ref{pad} with $n_0$ agents, $m_0$ goods and minimum extension
charity $k$, where
\[
 n_0=L+2t+2q+3,\qquad m_0=4s+1,\qquad
 k=s-2q-2.
\]
\end{lemma}
\begin{proof}
Use the positions, bundles and constants of Lemma~\ref{sparse}, now with
$0,\ldots,L-1$ single, the rest double, and $k$ pool goods. Retain the $r,t$
weights except as specified below. Each $s_i$ now values only $A_i,B_i$
at $1/2$ each and $C_i$ at two.

Make $\{0\}$ a class. Partition $1,\ldots,L-1$ into $q-1$ consecutive blocks
of length $q$ and a final block of length $q-1$. Split each block by parity.
The $2q+1$ classes have size at most $q$ and diameter at most $q-1$ in the
linear order. Adjacent singles are separated even across the cyclic boundary.
Write $c(i)$ for the class of $i$.

For each class $c$ add a \emph{blocker} $d_c$ holding $D_c$. With
$\eta_i=10^{-i-2}$ its weights are
\[
 v_{d_c}(D_c)=1,\quad v_{d_c}(A_{i+1})=1-\eta_i,\quad
 v_{d_c}(B_i^1)=v_{d_c}(B_i^2)=2\eta_i\quad(i\in c).
\]
For $\ell=0,1$ add a guard $z_\ell$ holding $H_\ell$, valuing it at one
and every $D$ at two. Agent $r_0$ also
values both $H$ goods at two each. Unspecified weights vanish.

There are $L+2t+2q+3$ agents and $3s+2q+3+k=4s+1$ goods.
Everyone starts at one. Position agents see at most an anchor in another
position's nonsingleton, and guards see zero. A blocker sees the anchor
only if the predecessor belongs to its class and private goods only at
class members. These disjoint cases give at most one.
Thus all nonsingletons are unenvied, including $r_0$'s, and the start is EFX.

\paragraph{Forced choices.}
There are $n_0$ large goods ($A,C,D,H$). The rest give at most
$2b+sp<1$ to $a_i$, $1/2$ to $s_i$, zero to guards and
$4\sum_{i\ge0}\eta_i=2/45$ to blockers. Thus each agent takes exactly
one positively valued large good. Only $r_0$ or $z_\ell$ can take $H_\ell$.
Some guard therefore keeps its $H$ and has utility one. Deleting any
companion of a $D$ would leave this guard value two, so each $D$ is a singleton.

At a double position either $t_i$ takes $C_i$, forcing $s_i$ to take $A_i,B_i$,
or $s_i$ takes $C_i$, forcing $t_i$ to take $A_{i+1}$ and a pool good.
Singles take their own or the next anchor unless $r_0$ takes an $H$.
Two implications control the number of pool goods required.
\begin{enumerate}
\item If $d_{c(i)}$ retains its $D$, a shifted $r_i$ needs a pool good.
Otherwise it needs both private goods. Deleting one leaves the blocker
value at least $1-\eta_i+2\eta_i>1$.
\item An unshifted $r_j$ with a pool good needs a third good since
$1-2b+p<1$. Deleting it forces $a_{j-1}$ to attain at least $a+p>1$,
requiring a pool good if that position is unshifted.
\end{enumerate}

\paragraph{Displacing a guard.}
Suppose $r_0$ takes $H_\ell$. Then $z_\ell$ takes some $D_c$ and the other
guard keeps its $H$. Only the corresponding blockers can now take the
remaining $D$ goods. The displaced blocker $d_c$ takes $A_{i+1}$ for some
$i\in c$.

Positions $1,\ldots,i$ are unshifted. Indeed, if $i>0$, only position $1$
can now take $A_1$, forcing each subsequent anchor through $A_i$ in turn.
Positions $i+1,\ldots,s-1$ shift since the first lacks its anchor and
each shift forces the next. For $i=s-1$ the blocker took
$A_0$ and the suffix is empty. Only members of $c$ in the suffix can avoid taking
a pool good, so the suffix needs at least $s-1-i-q$ pool goods. For
$i=0$ this exceeds $k$.

For $i>0$ the blocker needs another $\eta_i$ in value. Later private goods
give at most $4\sum_{j>i}\eta_j=4\eta_i/9<\eta_i$. Thus it takes a private
good of some $h\in c$ with $h\le i$. Since $\{0\}$ is separate and $c$
has diameter at most $q-1$, we have $h\ge1$ and $h\ge i-q+1$.
The unshifted $r_h$ now gets at most $1-b$ without a pool good.
Implication 2 propagates this requirement back through position $1$.
Together the disjoint prefix and suffix require at least
\[
 h+(s-1-i-q)\ge(i-q+1)+(s-1-i-q)=s-2q>k
\]
pool goods. This rules out displacement.

\paragraph{No pool recipient.}
Both guards keep their $H$ and all blockers their $D$. Any shift forces
a full shift, requiring $s$ pool goods by implication 1 and the double
position rule. Thus all positions are unshifted. Each $s_i$ has utility
one, forcing $C_i$ to be a singleton by EFX. A pool good at a double
position must go to $s_i$. Deleting $B_i$ forces $a_{i-1}$ to reach
$a+p>1$ and hence take a pool good. Together with implication 2 this
would require $s$ pool goods. No position gets one. Now $r_0$ has utility
one, forcing both $H$ goods to be singletons. The $D$ goods already are,
so all $k$ pool goods remain, as at the start.

\paragraph{Complete EFX without floors.}
Keep $D,H$ with their owners. Give each $C_i$ alone to $s_i$ and $A_{i+1}$
to $a_i$. Put the four private goods of $0,1$ with $a_{L-2}$ and all
remaining $B$ goods with $a_0$. Give the $k\le s-2$ pool goods singly
to distinct other anchor holders.

Each $a_i$ has utility at least $a$. Individual goods in anchor and pool pairs
are worth at most $a$ to these agents, at most one to blockers and zero
to guards. Each $s_i$ has utility two and sees at most one outside its bundle.

Both bundles containing $B$ goods are unenvied. Their anchors are $A_1$
at $a_0$ and $A_{L-1}$ at $a_{L-2}$. Only $r_1$ and $r_{L-1}$, respectively, value
these anchors among outside $r$ agents. Each sees $1-2b<a$ and neither
private good there. Other outside $r$ agents see at most
$2b$, and outside $t$ agents and guards see zero. Only $d_{\{0\}}$ values
$A_1$ among blockers, and only $d_{c(L-2)}$ values $A_{L-1}$. The latter
class lies in the last block and excludes $0,1$. Thus no blocker sees
both an anchor and private goods in either bundle, and all private goods
give at most $2/45$. Remaining singletons satisfy EFX. In particular
$a_0$ supplies the unenvied bundle for padding.
\end{proof}

\subsection{Choosing the parameters}
\begin{proof}[Proof of Theorem~\ref{main}]
Since $U\le S$ by definition, it remains to show $S-C(n,m)\le2+6\sqrt D$.
For $D=0$ and $S\ge2$, take $s=S,r=0$ in Lemma~\ref{sparse}.
Since $n\ge2S$, padding needs $n+2S-1\le m$ goods and gives charity
at least $S-1$. Smaller $S$ are immediate.

For $1\le D<36$, we have $m\ge4S>2n$. Padding the $2n$ example with
zeros gives $C(n,m)\ge\fl{n/2}-1$ whenever positive. Thus
$S-C(n,m)\le D/2+3/2\le2+6\sqrt D$.

For $D\ge36$ take
\[
 q=\fl{\sqrt D}-2,\quad L=q^2,\quad
 t=\fl{(n-L-2q-3)/2},\quad s=L+t.
\]
Then $q\ge4$ and $L+2q+3\le(q+2)^2\le D\le n$, so $t\ge0$.
With $\varepsilon=n-n_0\in\{0,1\}$ in Lemma~\ref{large},
\[
 2(S-s)=D-L+2q+3+\varepsilon>0.
\]
Hence $s\le S-1$. Adding $\varepsilon$ agents requires
$4s+1+\varepsilon\le4S\le m$ goods. Fill the rest with zeros.
As $D<(q+3)^2$, the resulting lower bound $k=s-2q-2$ satisfies
\[
 S-k=\frac{D-L+2q+3+\varepsilon}{2}+2q+2
 <6q+\frac{17}{2}\le6\sqrt D .
\]
Lemma~\ref{pad} preserves complete EFX without floors throughout.
\end{proof}

For $(n,m)=(900,3600)$, $S=D=900$, $q=t=28$ and $s=812$. Adding one
agent with a personal good and $350$ zeros gives $C(900,3600)\ge754$,
exceeding the theorem's guarantee of $718$.

\section{Open problems}
In Lemma~\ref{large} with $t=0$, $k/n_0\to1$ as $q\to\infty$. Is $U-C(n,m)$ bounded
by an absolute constant? Every lower-bound instance here admits complete
EFX once utilities may decrease. Uniformly sublinear charity for unrestricted
exact EFX remains open, including the $O(\sqrt n)$ target for $m\le2n$.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}